\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\pdftrailerid{}
\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{Dominating four-sets in tournaments of order 52}{\ResearchAdrian}{Dominating four-sets in tournaments}{Combinatorics}{Preprint}
\renewcommand{\ResearchAuthor}{\ResearchAdrian\par
  {\small\sffamily\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\wt}[1]{e(#1)}
\newcommand{\I}[1]{[\,#1\,]}
\makeatletter
\let\ReadTable\@@input
\makeatother
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\ResearchOpening
\begin{abstract}
Every tournament on 52 vertices has a set of four vertices that collectively beat all the others. This raises the reported lower bound for Sch\"utte's function \(f(4)\) from 52 to 53. A counterexample would have a pair with exactly eleven common predecessors. For every such pair, we prove that the eleven indegrees sum to at least 285. Adding the number of these indegrees above 25 gives at least 293. We then show by counting overlaps that the two inequalities cannot hold simultaneously at all such pairs. The proof uses exact finite computations to establish the local inequalities and to rederive the existence of the pair. Lean verifies the implication from two specified computational premises. Their evaluation is external.
\end{abstract}
\section{Four players against the field}\label{sec:start}

In a round robin with no draws, can four of the players be chosen so that everyone else lost to at least one of them? To see what can go wrong, consider seven players numbered modulo seven, each beating the players one, two and four places ahead. Any \emph{two} players have a common beater, since the nonzero differences of \(1,2,4\) exhaust the nonzero residues. Thus no two players together beat the rest. We determine what happens with four choices among 52 players.

Write \(i\to j\) if \(i\) beats \(j\). A tournament has exactly one such arc on each unordered pair and no loops. Let \(D(A)\) consist of all vertices beating every member of \(A\). We abbreviate \(D(\{i,j\})\) to \(D(i,j)\), and likewise for other sets. A set \(A\) dominates outwards precisely when \(D(A)=\varnothing\). Property \(S_k\) requires \(D(A)\ne\varnothing\) for every \(k\)-set. Let \(f(k)\) be the least order \(n\ge k\) allowing \(S_k\).

\begin{theorem}\label{thm:main}
Every tournament of order 52 has a dominating four-set.
\end{theorem}

\begin{corollary}\label{cor:bound}
\(53\le f(4)\le 67\).
\end{corollary}
\begin{proof}
A smaller example of order at least four could be enlarged to 52 by adding vertices losing to all old ones. Complete the old members of any new four-set to four old vertices and use their common predecessor. For the upper bound Graham and Spencer~\cite[p.~47]{GS} give the tournament on residues modulo 67 with \(i\to j\) when \(i-j\) is a nonzero square. This small example can also be checked by intersecting the four translates of the nonzero squares for each of the \(766\,480\) four-sets. The minimum intersection size is one.
\end{proof}

\subsection{What remains after earlier bounds}

Erd\H{o}s~\cite{E} studied Sch\"utte's question of how \(f(k)\) grows. The present theorem concerns one value of \(k\) in Problem~902~\cite{EP}. In domination terminology the forbidden tournament has domination number at least five. Reid, McRae, Hedetniemi and Hedetniemi~\cite[Corollary 7]{R} gave 48 as a lower bound on its order. Mukunda~\cite[Theorem 1.1]{M} raised the bound to 52 by finding a triple with at most four common predecessors at every relevant smaller order. He explicitly asks whether the bound can be raised to 53.

Call a pair \emph{tight} if it has exactly eleven common predecessors. For a hypothetical \(S_4\) tournament on 52 vertices, Mukunda~\cite[Theorem 1.6 and \S9]{M} used seven-vertex certificates to show that in the absence of a tight pair some indegree is at least 30. Patel~\cite{P1} excluded this alternative and thus forced a tight pair. Mukunda~\cite{MJ} and Patel~\cite{P2} both show that the eleven indegrees sum to at least 281. Patel~\cite{P2,P3} also gives the loss identities used below and a minimum indegree of 25. These results leave open the coexistence of the tight neighbourhoods. We give all the arguments needed here, including independent checks of the reductions at the two ends of the proof. We do not assume the computed certificates or the degree classification of those works.

\subsection{Proof of Theorem~\ref{thm:main} given three propositions}

Suppose henceforth that a tournament on 52 vertices has \(S_4\). Put
\[
 e_i=\abs{D(i)}-25,\qquad
 x_{ij}=\abs{D(i,j)}-12\quad (i\ne j),\qquad x_{ii}=0 .
\]
Thus \(\sum_i e_i=26\) and a tight pair has \(x_{ij}=-1\). For each tight pair \(P\) let
\[
 R=R_P=D(P),\qquad J=J_P=\sum_{i\in R}e_i,\qquad
 g=g_P=\abs{\{i\in R:e_i>0\}} .
\]
The net excess over 25 in the tournament is only 26. The first inequality below assigns at least ten units to each \(R\). The second controls how much excess two such sets can share when they overlap in five vertices.

\begin{proposition}[Local calculation]\label{prop:local}
Every tight pair satisfies
\begin{equation*}\tag{H}\label{H}
 J\ge10,\qquad J+g\ge18 .
\end{equation*}
\end{proposition}
\begin{proposition}[Overlap]\label{prop:global}
If \eqref{H} holds at every tight pair, there are no tight pairs.
\end{proposition}
\begin{proposition}[Tight pair, cf.\ Patel~\cite{P1}]\label{prop:signed}
There exists a tight pair.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:local} and~\ref{prop:global} contradict Proposition~\ref{prop:signed}. Hence some four-set has no common predecessor, as required.
\end{proof}

Sections~\ref{sec:counts}--\ref{sec:labels} give the overlap argument by hand. Sections~\ref{sec:arrays}--\ref{sec:trees} prove the local calculation by an exhaustive search on integer arrays. The search uses only the initial incidence facts of Section~\ref{sec:counts}. It does not require the minimum indegree bound proved in Section~\ref{sec:degree}. Section~\ref{sec:signed} treats the case without tight pairs by two signed sums on seven vertices. Section~\ref{sec:verification} specifies the executable checks and the scope of the formal verification.

\section{Counting at one pair and across two}\label{sec:counts}

Every triple \(t\) has at least five common predecessors. First extend \(t\) to a four-set to see that \(D(t)\) is nonempty. If \(1\le\abs{D(t)}\le4\), choose a four-set containing \(D(t)\) and let \(y\) beat its four members. Then \(y\notin t\), since all members of \(t\) lose to \(D(t)\). A beater of \(t\cup\{y\}\) would belong to \(D(t)\) and beat \(y\), a contradiction. Hence \(D(i,j)\) has minimum internal indegree at least five, so its order is at least eleven. This gives \(x_{ij}\ge-1\). Similarly \(\abs{D(i)}\ge23\).

We use three general counts. Let \(W(p)\) be the vertices beaten by \(p\). Write \(X_y(U)=\sum_{u\in U}x_{yu}\) and \(\wt{U}=\sum_{u\in U}e_u\). For \(N=D(p)\) of size \(m\),
\begin{align}
 X_p(N)&=\binom m2-12m, &
 X_p(N)+X_p(W(p))&=25m-\wt{N}-51\cdot12 .\label{eq:rows}
\end{align}
The first identity counts arcs inside \(N\). For the second, each \(u\in N\) beats \(25-e_u\) vertices other than \(p\). For distinct \(i,j\), the common successors number
\begin{equation}\label{eq:succ}
 \abs{W(i)\cap W(j)}=13+x_{ij}-e_i-e_j
\end{equation}
by removing \(D(i)\cup D(j)\) and the loser of the pair. Call \(i\) \emph{low} if \(e_i=0\) and \emph{high} if \(e_i>0\). For distinct lows \(p,y\),
\begin{equation}\label{eq:cross}
 X_y(D(p))+X_p(D(y))=-x_{py}.
\end{equation}
Indeed, count arcs from \(D(p)\) into \(D(y)\) and back. There are \(25^2-(12+x_{py})\) in all. Counting by recipient gives \(50\cdot12\) plus the two sums on the left and a correction of 13. Exactly one recipient equals the vertex defining the opposite set and receives 25 arcs instead of \(12+x_{ii}=12\).

\subsection{Local incidence identities}\label{sub:incidence}

Fix a tight pair \(P\). The tournament on its eleven predecessors \(R\) is regular, since its minimum indegree is five. The two endpoints beat nobody in \(R\). Each of the 39 remaining vertices \(y\), called exterior vertices, has a \emph{hit} \(H_y=W(y)\cap R\). Write
\[
 \delta_P(y)=6-\abs{H_y}=\abs{D(y)\cap R}-5\ge0
\]
by the triple bound. Set \(\delta_P=0\) on \(R\cup P\), and use \(\delta_P(U)\) for its sum on \(U\). We count hits with multiplicity. For any \(u\in R\), no hit contains all of \(D(u)\cap R\). Otherwise \(P,u,y\) would have no common predecessor. Nor can two hits cover \(R\), by the same test with their owners and \(P\).

For a pair \(p\subset R\) and triple \(t\subset R\), let \(c_p=\abs{D(p)\cap R}\), \(C_t=\abs{D(t)\cap R}\) and \(s_t=\abs{D(t)}-5\). Use \(x_p\) for the corresponding pair entry. Then \(1\le c_p\le4\). Apply \(S_4\) to \(P\cup p\) for the lower bound. Of the five internal predecessors of the loser of \(p\), one is the winner of \(p\). Also \(x_p\ge0\). In fact the nine triples through \(p\) have at least 45 predecessors counted with multiplicity, and each common predecessor of \(p\) contributes at most four, since it beats at most six in \(R\).

Write \(N_A\) for the number of hits containing \(A\). Removing the internal contributions gives
\begin{equation}\label{eq:incidence}
 N_i=20+e_i,\qquad N_p=12-c_p+x_p,\qquad N_t=5-C_t+s_t .
\end{equation}
In particular \(\sum_y\delta_P(y)=39\cdot6-(220+J)=14-J\). Let \(L_A\) be the total defect of hits containing \(A\), and \(V_i\) the sum of \(\delta(9-\delta)/2\) over hits containing \(i\). Then
\begin{align}
 X_i(R)&=5e_i-L_i, \label{eq:point}\\
 S_p:=\sum_{t\supset p}s_t&=3-c_p+4x_p-L_p,\label{eq:pair}\\
 T_i:=\sum_{t\ni i}s_t&=5+10e_i-V_i .\label{eq:triple}
\end{align}
All sums here range within \(R\). To get \eqref{eq:point}, sum \(N_p\) through \(i\), using \(\sum_{p\ni i}c_p=20\) and \(5-\delta\) other points per hit through \(i\). For \eqref{eq:pair} count three extensions per internal predecessor of \(p\) and \(4-\delta\) per exterior predecessor, then subtract 45. Sum this identity through \(i\) and divide by two to get \eqref{eq:triple}. These are the loss counts of~\cite{P2} in our notation.

In particular \(e_i\ge0\) on \(R\), and a low vertex there has zero \(x\) throughout \(R\) and belongs to no hit of positive defect. We also have, for \(i\in p\),
\begin{equation}\label{eq:cap}
 4x_p\le 2+c_p+10e_i-V_i+L_p\le6+10e_i
\end{equation}
since \(S_p\le T_i\) and \(V_i\ge L_p\).

\subsection{The cost of separating the endpoints}

From here through Section~\ref{sec:labels} suppose that \eqref{H} holds at every tight pair. Thus each has total defect at most four. If \(y\notin R\), count the wins in \(R\) of each member of \(D(y)\), obtaining
\begin{equation}\label{eq:external}
 X_y(R)=6(25+e_y)-\abs{R\cap D(y)}-6\abs{P\cap D(y)}
              -\delta_P(D(y))-132 .
\end{equation}
An exterior low \(y\) \emph{separates} the pair if it beats just one endpoint. The two disjoint contributions \(\delta_P(y)\) and \(\delta_P(D(y))\) sum to at most \(14-J\). Consequently
\begin{equation}\label{eq:separate}
 X_y(R)\ge J-7\ge3\quad\text{if \(y\) separates \(P\)},\qquad
 X_y(R)\le1\quad\text{if \(y\) loses to both.}
\end{equation}
For a tight arc \(i\to j\) put \(A_{ij}=\delta_P(D(i))\), \(B_{ij}=\delta_P(D(j))\). Since the intersection is \(R\),
\begin{equation}\label{eq:endpoints}
 A_{ij}+B_{ij}\le4,\qquad X_i(R)=7+6e_i-A_{ij},\quad
 X_j(R)=1+6e_j-B_{ij}.
\end{equation}

\subsection{Three ways for tight arcs to meet}\label{sub:meeting}

For distinct tight pairs \(P,P'\) with one shared endpoint put \(R'=D(P')\) and \(\abs{R\cap R'}=5+s\), where \(s\ge0\). The number of arcs between these sets, counted in both directions, is \(121-(5+s)\). On the other hand each recipient has five predecessors in the opposite set plus its defect for that set, with six extra instead for an endpoint. Equating the counts gives
\begin{equation}\label{eq:meeting}
 \delta_P(R')+\delta_{P'}(R)+6\big(\abs{P\cap R'}+\abs{P'\cap R}\big)=6-s .
\end{equation}

\begin{figure}[ht]
\centering
\begingroup\setlength{\unitlength}{1pt}
\newcommand{\threepoints}[3]{%
 \put(23,26){\makebox(0,0){\(#1\)}}%
 \put(63,66){\makebox(0,0){\(#2\)}}%
 \put(103,26){\makebox(0,0){\(#3\)}}}
\begin{picture}(392,78)
\put(0,0){\begin{picture}(126,78)
 \threepoints{i}{p}{j}
 \thicklines\put(30,33){\vector(1,1){26}}\put(96,33){\vector(-1,1){26}}
 \thinlines\put(32,26){\vector(1,0){62}}
 \put(63,6){\makebox(0,0){\small \(s=0\)}}
\end{picture}}
\put(133,0){\begin{picture}(126,78)
 \threepoints{j}{i}{k}
 \thicklines\put(56,59){\vector(-1,-1){26}}\put(70,59){\vector(1,-1){26}}
 \thinlines\put(32,26){\vector(1,0){62}}
 \put(63,6){\makebox(0,0){\small \(B_{ij}+B_{ik}\le2\)}}
\end{picture}}
\put(266,0){\begin{picture}(126,78)
 \threepoints{i}{p}{j}
 \thicklines\put(30,33){\vector(1,1){26}}\put(70,59){\vector(1,-1){26}}
 \thinlines\put(94,26){\vector(-1,0){62}}
 \put(63,6){\makebox(0,0){\small \(B_{ip}+A_{pj}\ge6\)}}
\end{picture}}
\end{picture}
\endgroup
\caption{Applications of \eqref{eq:meeting} under \eqref{H}. The two sloping arcs are tight. The horizontal arc specifies only the direction between the other vertices.}\label{fig:meet}
\end{figure}

\paragraph{Common head.}
For \(i\to p\) and \(j\to p\), one tail belongs to the opposite set. Thus \(s=0\) and both defect sums in \eqref{eq:meeting} vanish.

\paragraph{Common tail.}
For \(i\to j,i\to k\), take \(j\to k\). No endpoint is in the opposite set. Both sets lie in \(D(i)\), so \(A_{ij}+A_{ik}\ge6-s\). The vertex \(k\) has defect \(s\) for \(ij\) and lies outside \(D(i)\cup D(j)\), whence \(A_{ij}+B_{ij}+s\le4\). Adding \(A_{ik}+B_{ik}\le4\) gives
\begin{equation}\label{eq:tail}
 B_{ij}+B_{ik}\le2 .
\end{equation}
Mark a tight arc when its \(B\) is at least two. At most one marked arc leaves each vertex.

\paragraph{Directed cycle.}
For \(i\to p\to j\to i\) with the first two arcs tight, again there is no endpoint contribution. Both sets lie in \(D(p)\). In addition \(i\in D(p)\setminus R_{ip}\) has defect \(s\) for \(pj\). Therefore
\begin{equation}\label{eq:cycle}
 B_{ip}+A_{pj}\ge(6-s)+s=6 .
\end{equation}
Figure~\ref{fig:meet} records just the three configurations used in the proof.

\section{Minimum indegree from overlap}\label{sec:degree}

\begin{lemma}\label{lem:min}
Under \eqref{H}, every vertex has indegree at least 25.
\end{lemma}

\begin{proof}
Fix \(p\), put \(N=D(p)\) and \(F=\wt{N}\). The minimum internal indegree in \(N\) is at least eleven. We treat the two possible small orders.

\paragraph{Order 23.}
Then \(N\) is regular. All 23 arcs into \(p\) are tight and each member of \(N\) lies in eleven of their sets \(R\). Thus \(11F\ge230\). Yet each of the 28 victims of \(p\) has at least eleven predecessors in \(N\), by the pair bound applied with \(p\). A member \(v\) of \(N\) beats \(14-e_v\) of these victims after its eleven internal wins and its win over \(p\). Hence \(28\cdot11\le23\cdot14-F\), a contradiction. This proves \(e\ge-1\) everywhere.

\paragraph{Order 24.}
For \(i\in N\) put \(k_i=\abs{D(i)\cap N}-11\ge0\), so \(\sum k_i=12\). Let \(L=\{i\in N:k_i=0\}\), of size \(\ell\ge12\). These vertices are exactly the tails of tight arcs into \(p\). Put \(R_i=D(i,p)\) for \(i\in L\). Each two such sets meet in five vertices and each has zero defect on the other by \eqref{eq:meeting}.

A vertex outside all these sets in \(N\) beats nobody in \(L\). There is at most one such vertex in \(L\), a sink there. If such a vertex \(u\) is outside \(L\), it has \(k_u\ge\ell-11\). The other \(23-\ell\) positive entries are at least one, exhausting the total twelve. Thus equality holds, \(u\) loses in \(N\) precisely to \(L\), and every other positive entry is one. In particular there is at most one such \(u\). Since all covered vertices have nonnegative \(e\), one set \(R_i\) already gives \(F\ge10-2=8\).

By \eqref{eq:rows}, \(X_p(W(p))=-F\). Hence at least \(F\) tight arcs leave \(p\). For any such \(p\to j\) there is an \(i\in L\) losing to \(j\), since \(\ell>11=\abs{D(p,j)}\). Thus \eqref{eq:cycle} gives \(B_{ip}\ge2\). Some vertex in \(N\) has positive defect for \(ip\). It cannot be in \(L\), since the intersections have size five and the endpoints have defect zero. Nor can it belong to any \(R_v\), by the vanishing just proved. This establishes existence of the exceptional \(u\) above.

Fix a tight \(p\to j\) and another tight \(p\to v\). Write \(5+s=\abs{D(p,j,v)}\). As in the common-tail calculation,
\[
 A_{pj}+A_{pv}\ge6-s,\qquad A_{pv}+s\le4 ,
\]
where the second inequality uses the defect of \(j\) for \(pv\) outside \(D(p)\). Hence \(2\le A_{pj}\le4\). By \eqref{eq:endpoints}, \(X_p(R_{pj})=1-A_{pj}\), and \(k_i=1+x_{pi}\) on \(N\). We obtain
\begin{equation}\label{eq:k}
 8\le\sum_{i\in R_{pj}} k_i\le10.
\end{equation}
Except at \(u\), \(k_i=\I{u\to i}\). If \(u\notin R_{pj}\), it would beat at least eight members of that set, exceeding the hit limit six. Thus \(u\in R_{pj}\) for \emph{every} such \(j\), with five internal wins there. The sum in \eqref{eq:k} is \(k_u+5=\ell-6\). It follows that \(14\le\ell\le16\).

Now \(e\ge0\) on \(N\). Indeed \(u\) is covered by an outgoing set and a sink in \(L\) would have at least thirteen losses in \(N\) instead of eleven. The wins of \(u\) over \(p\), the \(23-\ell\) other positive \(k\)-positions and the tight outgoing endpoints give
\(26-e_u\ge24-\ell+F\). On \(U=N\setminus\{u\}\), therefore, \(\wt{U}\le\ell+2\).

\paragraph{An integral moment bound.}
For \(v\in U\) let \(a_v\) count the sets \(R_i\) containing \(v\), and put \(w_v=e_v+\I{e_v>0}\). We have \(a_v\le11\). It counts wins over \(L\), and a vertex of \(L\) has twelve wins in \(N\), one of them over \(u\). A vertex outside \(L\) has at least twelve losses in \(N\). On \(U\) the sizes, intersections and \eqref{H} give
\[
 \sum a=11\ell,\quad \sum a^2=5\ell^2+6\ell,\quad
 \sum ae\ge10\ell,\quad \sum aw\ge18\ell .
\]
For each position we have
\[
 4a(e+w)\le90e+3(a-6)(a-7).
\]
At \(e=0\) this follows by integrality. At \(e\ge1\) the right side minus the left is \(3(a-8)(a-9)+(90-8a)(e-1)\ge0\). Summing over the 23 positions yields
\[
 112\ell\le90(\ell+2)+3(5\ell^2+6\ell-143\ell+42\cdot23).
\]
The right side minus the left is \(15\ell^2-433\ell+3078\), taking values \(-44,-42,-10\) for \(\ell=14,15,16\), respectively.
\end{proof}

\section{Low vertices incident with tight arcs}\label{sec:clean}

By Lemma~\ref{lem:min} every vertex is now low or high. Let
\[
 b=26-\#\{\text{high vertices}\}=\sum_{e_v>0}(e_v-1).
\]
There are \(26+b\) lows. Call a low vertex \emph{active} if it sends a tight arc. Let \(z\) be their number, \(z'\) the number sending a marked arc. Let \(C\) be the inactive lows and \(n=\abs C=26+b-z\). For any low \(p\), with \(N=D(p)\), \eqref{eq:rows} gives
\begin{equation}\label{eq:low}
 X_p(N)=0,\qquad X_p(W(p))=13-\wt{N}.
\end{equation}

\begin{lemma}\label{lem:active}
At least \(3z\) different vertices send marked arcs to active lows. In particular
\begin{equation}\label{eq:active}
 3z+2z'\le26-b+z',\qquad z\le8,\qquad n\ge18+b .
\end{equation}
\end{lemma}
\begin{proof}
If a low \(p\) sends a tight arc to \(j\), then \(R_{pj}\subset N\) and \(X_p(R_{pj})=7-A_{pj}\). By \eqref{eq:low} at least that many vertices \(i\in N\setminus R_{pj}\) send tight arcs to \(p\). Each loses to \(j\), so \eqref{eq:cycle} marks its arc to \(p\). We have \(7-A_{pj}\ge3\), and at least five if \(p\to j\) is itself marked. Each vertex sends at most one mark by \eqref{eq:tail}. Only highs and the \(z'\) specified lows can send one.
\end{proof}

\subsection{Two or more incoming tight arcs}

For \(p\in C\) let \(T_p=\{i:i\to p,\ x_{ip}=-1\}\) and \(t_p=\abs{T_p}\). Call \(p\) multiple if \(t_p\ge2\). Its predecessor set \(N\) has \(\wt{N}\le13\), since no negative \(x\) leaves \(p\). For different \(i,j\in T_p\), abbreviate \(R_i=R_{ip}\), \(J_i=J_{ip}\), \(g_i=g_{ip}\), and likewise for \(j\). The intersection has size five. Thus
\[
 13\ge \wt{R_i\cup R_j}\ge J_i+g_j-5,\qquad
 13\ge \wt{R_i\cup R_j}\ge J_j+g_i-5 .
\]
The right sides sum to at least 26 by \eqref{H}, forcing equality everywhere. All incoming sets have the same \(g\) and \(J=18-g\). Every intersection is entirely high and every union contains every high in \(N\). Also \(\wt{N}=13\), so \eqref{eq:low} makes all outgoing \(x\) at \(p\) zero. The sum of the positive \(x\) at \(p\) is exactly \(t_p\).

Here \(5\le g\le8\). Of the \(2g-5\) highs in \(N\), each is missed by at most one set. Each low belongs to at most one. Counting omissions and memberships gives
\[
 t_p(g-5)\le2g-5,\qquad t_p(11-g)\le30-2g .
\]
With \(b\ge J-g=18-2g\) and \eqref{eq:active} these imply Table~\ref{tab:multi}. In particular \(t_p\le J_i-7\) for any \(p\in C\) and \(i\in T_p\), including the case \(t_p=1\).

\begin{table}[ht]
\centering
\caption{Bounds at a multiple vertex, before excluding three or more tails. The last two columns give lower bounds.}\label{tab:multi}
\begin{tabular}{rrrrr}
\toprule
\(g\)&Upper bound on \(t_p\)&\(J-7\)&\(n\)&\(n-2(11-g)\)\\
\midrule
5&3&6&28&16\\
6&3&5&26&16\\
7&4&4&23&15\\
8&3&3&20&14\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:tails}
If \(p,y\in C\) and \(p\to y\), every member of \(T_p\) beats \(y\). Moreover \(t_p\le3\), with equality only for three low tails forming a directed cycle.
\end{lemma}
\begin{proof}
Suppose \(y\) beats \(i\in T_p\). It separates \(i,p\), so by \eqref{eq:separate} the positive terms of \(X_y(D(p))\) total at least \(J_i-7\ge t_p\). In \(X_p(D(y))\) at most \(t_p-1\) negative units occur, since \(i\notin D(y)\). If any negative term occurs in \(X_y(D(p))\), some tail of \(y\) beats \(p\). Thus \(p\) separates that tail and \(y\), giving at least \(t_y\) positive units in \(X_p(D(y))\) to offset the at most \(t_y\) negative units in the other sum. In either case \eqref{eq:cross} is impossible, as \(x_{py}\ge0\).

At a multiple \(p\), a vertex of \(C\) beating a tail \(i\) must therefore beat \(p\) too, hence belongs to \(R_i\). There are at most \(11-g\) such vertices. The tails themselves are outside \(C\). Any two tails have at least \(n-2(11-g)>13\) common victims in \(C\), so their \(x\) is positive by \eqref{eq:succ}.

A high tail misses its own set, hence lies in all the others. It beats all other tails, so there is at most one high tail. In a transitive triple of tails the two winners belong to the incoming set of the loser. At least one winner is low, contradicting their positive \(x\) by \eqref{eq:point}. Four vertices always contain a transitive triple, by taking a vertex with at least two wins. A cycle of three tails cannot contain a high tail.
\end{proof}

\subsection{Excluding all incoming tight arcs at inactive lows}

\begin{lemma}\label{lem:clear}
Every \(p\in C\) is free of tight arcs in both directions.
\end{lemma}
\begin{proof}
First suppose \(y,p\) are multiple and \(y\to p\). Since \(y\) is low, it cannot lie in the intersection of two incoming sets at \(p\). It therefore loses to some \(i\in T_p\), separating \(i,p\). This requires at least three net units of \(x\) from \(y\) to \(R_i=D(i,p)\). Since the total positive part at \(y\) is \(t_y\le3\), we have \(t_y=3\) and none of \(T_y\) belongs to \(R_i\). All three beat \(p\) by Lemma~\ref{lem:tails}. Thus none beats \(i\), and \(i\notin T_y\) since the tails there form a cycle. Hence \(i\) beats all three and \(y\), so belongs to all three incoming sets at \(y\). It is high. This precludes \(t_p=3\). We have proved that between two multiple vertices the winner has three tails and the loser two. In particular there are at most two multiple vertices.

If \(t_p=1\), at least \(n-3\) other vertices \(y\in C\) have at most one tail. None can separate \(p\) and its tail. Indeed the three positive units then needed on \(D(p)\) could not be balanced in \eqref{eq:cross} by at most two negative units in all. At most \(11-g\) of these \(y\) beat both endpoints and at most twelve lose to both by \eqref{eq:succ}. But \(n-3\ge15+b>23-g\), since \(b+g\ge J\ge10\) for this pair.

Suppose now \(t_p=3\). Each tail beats every member of \(C\). For victims of \(p\) in \(C\) this is Lemma~\ref{lem:tails}. If \(y\in C\) beats \(p\), it cannot be multiple by the comparison just proved, so \(t_y=0\). Again it separates an incoming pair at \(p\). As all its \(x\) are nonnegative, \(X_y(D(p))\ge3\), forcing \(X_p(D(y))\le-3\) by \eqref{eq:cross}. Thus all three tails beat \(y\).

Write the cycle \(i\to j\to k\to i\). The common victims of \(i,k\) include all of \(C\), giving \(x_{ik}\ge n-13\ge7\) by Table~\ref{tab:multi}. Apply \eqref{eq:cross} to \(i,p\). Since the outgoing \(x\) at \(p\) are zero, \(X_p(D(i))=X_p(R_i)\ge-1\), with only \(k\) a possible negative. Hence \(X_i(N)\le2\). Yet \(x\) from \(i\) is zero throughout \(R_j\), which contains \(i\) as a low, and \(X_i(R_k)\ge3\), since \(i\) separates \(k,p\). Their union has 17 vertices, contributing at least three. Its complement in \(N\) has eight vertices including \(k\), so contributes at least \(7-7=0\), a contradiction.

Finally a vertex with two tails would be the sole multiple vertex, with all other \(y\in C\) having \(t_y=0\). For either incoming pair the same count as in the one-tail case applies, again with at most two negative units in \eqref{eq:cross}.
\end{proof}

\section{Common victims and the last two labels}\label{sec:labels}

For each vertex \(i\) let \(s_i^\ast\) be its row in the skew sign matrix, with \(+1\) for wins, \(-1\) for losses and zero on the diagonal. Each has squared norm 51. The two agreement counts \(\abs{D(i,j)}\) and \eqref{eq:succ} among the 50 external positions give
\begin{equation}\label{eq:gram}
 \langle s_i^\ast,s_j^\ast\rangle=4x_{ij}-2(e_i+e_j)\qquad(i\ne j).
\end{equation}
Let \(Q\) be the vertices losing to all of \(C\). For \(y\in C\), all \(x_{yi}\ge0\), by Lemma~\ref{lem:clear}. Both sums in \eqref{eq:cross} vanish for \(p,y\in C\), \(p\ne y\), as does \(x_{py}\). The same vanishing on \(D(y)\) follows from \eqref{eq:low}. Hence
\begin{equation}\label{eq:Q}
 y\in C,\ x_{yi}>0\quad\Longrightarrow\quad i\in Q .
\end{equation}
The rows on \(C\) are pairwise orthogonal. Their sum has squared norm \(51n\), at least \(\abs Q n^2\) by looking only at the \(Q\)-columns. Thus \(\abs Q\le2\).

No \(q\in Q\) can be an endpoint of a tight pair. Indeed,
\begin{equation}\label{eq:budget}
 \wt{D(q)}=26-e_q-\wt{W(q)}
 \le \#\{\text{low vertices in }W(q)\}\le z\le8 ,
\end{equation}
since \(\abs{W(q)}=26-e_q\) and every high victim costs at least one unit. A tight pair at \(q\) would require at least ten units among its predecessors.

\begin{lemma}\label{lem:label}
Every tight pair \(P\) has exactly one member of \(Q\) in \(R_P\). Call it the label of \(P\).
\end{lemma}
\begin{proof}
Among the \(n\) vertices in \(C\), at most \(11-g\) beat both endpoints and at most twelve lose to both. The endpoints are outside \(C\). Thus at least \(n-23+g\ge5\) vertices separate them, using \(b+g\ge J\ge10\). By \eqref{eq:separate} and \eqref{eq:Q}, \(R_P\) meets \(Q\).

If \(i,j\in R_P\cap Q\) are distinct, then \(x_{ij}\ge n-12\) since all of \(C\) beat both. By \eqref{eq:active}, \(3n\ge52+4b\). Yet \(2\min(e_i,e_j)\le b+2\), so \eqref{eq:cap} gives
\[
 (64+16b)/3\le4x_{ij}\le6+5(b+2),
\]
which is impossible for \(b\ge0\).
\end{proof}

For a label \(q\) write \(d_q=\abs{D(q)\setminus C}=z-b-1+e_q\le z\). From its own set \(R\), \eqref{eq:point} and symmetry of the nonnegative \(x\) on \(R\) give
\begin{equation}\label{eq:labeldeg}
 5e_q-(14-J)\le X_q(R)\le\sum_{v\in R\setminus\{q\}} X_v(R)
       \le5(J-e_q).
\end{equation}
Thus \(10e_q\le4J+14\), so \(e_q\le7\).

\begin{proof}[Proof of Proposition~\ref{prop:global}]
Assume some tight pair exists. If \(z=0\), any label has \(d_q=0\) and \(e_q=b+1\). Its five internal predecessors are in \(C\), giving \(g\le6\). Every other high has excess one, so \(J=e_q+g-1\). Then \eqref{H} requires \(e_q\ge19-2g\ge7\), whereas \eqref{eq:labeldeg} gives \(6e_q\le4g+10\le34\). Therefore \(z>0\).

For every label and \emph{every} tight pair, \(d_q\le g\). Indeed \(g\ge4\) by \eqref{H} and \(J\le14\). If \(g\ge6\), use \(3z\le26-b\le8+2g\) and integrality. If \(g=4,5\), use \(b\ge18-2g\), \(3z\le26-b\) and \(d_q\le z+6-b\) to obtain respectively \(d_q\le1,4\).

Take an active low \(p\) and any tight neighbour \(k\), in either direction. The label \(q\) of this pair beats \(p,k\). By \eqref{eq:budget} the pair \(q,k\) is not tight, so \(k\) has at least \(12-d_q\ge12-g\) predecessors in \(C\). At most \(11-g\) beat \(p\) too. Choose \(y\in C\) beating \(k\) and losing to \(p\). It separates \(p,k\). By \eqref{eq:separate}, \eqref{eq:Q} and uniqueness of the label we have \(x_{yq}\ge3\). Since \(q\to p\), \eqref{eq:cross} gives \(X_p(D(y))\le-3\). Some tight neighbour \(j\) of \(p\) therefore beats \(y\). Now \(y\) loses to both \(p,j\), so its entry at their label is at most one by \eqref{eq:separate} and nonnegativity. This label differs from \(q\).

Consequently \(Q\) has exactly two members and both beat every active low. Any tight neighbour of an active low must beat the member of \(Q\) missing from their common predecessors. Equality with this missing vertex is impossible by \eqref{eq:budget}. Such neighbours lie outside \(C\) and therefore belong to two sets of total size at most \(2z\), the predecessors of the two labels outside \(C\). Lemma~\ref{lem:active} requires at least \(3z\) distinct such neighbours. This contradicts \(z>0\).
\end{proof}

\section{Covering all local arrays}\label{sec:arrays}

We now prove Proposition~\ref{prop:local}, starting afresh from Section~\ref{sub:incidence}. Neither \eqref{H} nor any result derived from it will be used. The unknown data consist of a regular tournament on \(R\), nonnegative integers \(e_i,x_p,s_t\) within \(R\), and the multiplicities of its possible hits. We require \eqref{eq:incidence}, the total of 39 hits, and the two restrictions on covering \(D(u)\cap R\) or all of \(R\). This allows us to forget every arc between exterior vertices. It is enough to rule out even these relaxed arrays when
\begin{equation}\label{eq:bad}
 J\le9\quad\text{or}\quad J+g\le17 .
\end{equation}

\subsection{Two changes to short hits}

Replace a one- or two-point hit by the empty hit. Subtract one from \(e_i\) at each of its points and from \(x_p\) at its pair, if any. The pair entry was at least one, since \(L_p\ge4\), \(3-c_p\le2\) and \(S_p\ge0\) in \eqref{eq:pair}. The triple entries do not change. Equations~\eqref{eq:incidence} still hold, hence so does \eqref{eq:point}, giving \(e_i\ge0\) again. The covering restrictions persist. Neither \(J\) nor \(g\) increases, so \eqref{eq:bad} persists. This operation is on arrays only. No tournament with the new counts need exist.

Let \(r,c,a,b,f\) be the multiplicities by size \(0,3,4,5,6\), respectively, with sum 39. In the rest of the computation \(b\) denotes the number of five-hits. Summing \eqref{eq:incidence} gives
\begin{align}
 J&=14-6r-3c-2a-b,\notag\\
 X:=\sum_p x_p&=15f+10b+6a+3c-550,\label{eq:masses}\\
 S:=\sum_t s_t&=20f+10b+4a+c-715.\notag
\end{align}
Indeed each of the eleven internal rows contains ten pairs and ten triples. Enumerate \(0\le r\le2,\ 0\le c\le4,\ 0\le a\le7,\ 0\le b\le14\), the bounds from \(J\ge0\). Keep \(X,S\ge0\). If \(J=0\), \eqref{eq:point} permits only zero or six as a defect, contradicting total defect 14. For \(1\le g\le\min(11,J)\), require \eqref{eq:bad} and that \(g\) be at least the largest size of a hit of size three through five, if present. Indeed every such hit is supported on positive \(e\) by \eqref{eq:point}. This gives 134 tuples \((r,c,a,b,g)\).

The second change combines cases. When \(c=1\) and \(J\in\{9,10\}\), call the unique three-hit \(U\). Omit it from the \emph{point and pair} counts only, reducing the corresponding \(e_i\) and \(x_p\) entries by one. For each of its pairs, \(L_p\ge3\) previously forced \(x_p\ge1\). Equation~\eqref{eq:point} persists since each affected row loses two units of \(x\) and three units of defect load. Thus the new \(e\) is nonnegative. Keep a variable for every possible position of \(U\), with total one, contributing to the triple counts. Write \(\varepsilon=1\) in this mode and \(\varepsilon=0\) otherwise.

Call the nonempty hits other than the omitted hit \emph{ordinary}. Use the adjusted \(e,x\) below. Write \(N_A^\circ,L_A^\circ,V_i^\circ\) for the corresponding counts and charges on ordinary hits, and \(\eta_A=\I{\varepsilon=1,\ A\subseteq U}\), taken as zero if \(\varepsilon=0\). Then
\begin{align}
 N_i^\circ&=20+e_i,&N_p^\circ&=12-c_p+x_p,&
 N_t^\circ+\eta_t&=5-C_t+s_t ,\label{eq:adjust}
\end{align}
\begin{align}
 X_i(R)&=5e_i-L_i^\circ,\qquad S_p=3-c_p+4x_p-L_p^\circ+\eta_p,\notag\\
 T_i&=5+10e_i-V_i^\circ+\eta_i . \label{eq:cost}
\end{align}
In fact the omitted hit cost three on each pair and nine on each point in \eqref{eq:pair}--\eqref{eq:triple}. The adjustments leave exactly one unit in each formula. The masses of \(e,x,s\) are now \(J-3\varepsilon,X-3\varepsilon,S\).

Let \(K\) be the adjusted positive support and \(h=\abs K\). When \(\varepsilon=0\) take \(h=g\). Otherwise \(K\cup U\) was the old support, so \(g-3\le h\le\min(g,J-3)\). Ordinary hits shorter than six still lie in \(K\). For \(J=9\) there is one four-hit or two five-hits, giving respectively \(4\le h\le6\) or \(5\le h\le6\). For \(J=10\) there is one five-hit, \(5\le h\le7\), and \(\abs{K\cup U}\le7\) by \eqref{eq:bad}. At \(J=9\) the corresponding cap nine is automatic. In particular the omitted three-hit is allowed to extend outside \(K\).

\subsection{The underlying eleven vertices}

Each row of \file{rr.txt} gives a regular tournament on eleven vertices. Skip five metadata fields and read eleven win masks, with bit \(j\) denoting a win over vertex \(j\) in zero-based order. Here is a check on completeness independent of their generation. For each orientation, refine an ordered partition, starting with one cell, by the vectors of wins into its cells. Split each cell in lexicographic order of the vectors. When stable, branch by singling out each possible member of the first nonsingleton cell before the remainder. Continue to discrete orders. Relabelling transports the whole tree and different leaves give different orders. The least labelled orientation at a leaf specifies the isomorphism class. Its multiplicity is the automorphism order, since all relabellings giving that leaf value differ by automorphisms and the search respects them.

The minima are distinct, giving the count also listed by McKay~\cite{McK}. Of the 1,223 types, 1,205 have trivial automorphism group. Orders \(3,5,9,11,55\) occur \(6,7,1,3,1\) times respectively. Summing \(11!\) divided by these orders gives \(48\,251\,508\,480\). To count all labelled possibilities separately, start with eleven required loss counts of five. Remove a fixed vertex of maximum requirement \(m\), choose the \(m\) others that beat it, and decrement the requirement of each remaining loser to it. Reject impossible requirements and count the empty list once. Equal histograms have equal counts by relabelling, so choices within each bucket carry binomial factors. The recursion gives the same total, excluding missing classes.

Retaining precisely the orientations with \(c_p\ge1\) throughout gives 551 types. We use \emph{every} mask for \(K\), including masks equivalent by symmetry. Table~\ref{tab:schedule} gives 120 ordinary and eight adjusted calls. A range contributes \(\sum_h\binom{11}h\) masks per type. The total is \(46\,101\) per type, hence \(25\,401\,651\) initial boxes. Coverage requires only that every counterexample enter a box. Some alternatives before the second change can map to the same call.

\begin{table}[ht]
\centering
\caption{Complete schedule for the local test. Each half lists inclusive integer ranges for the last coordinate. The mode is \(d=3+\varepsilon\). One call fixes all six entries, then considers every retained orientation and every \(h\)-set.}\label{tab:schedule}
\small
\begin{tabular}{rrrrrr@{\hspace{12mm}}rrrrrr}
\toprule
\(d\)&\(r\)&\(c\)&\(a\)&\(b\)&\(h\)&\(d\)&\(r\)&\(c\)&\(a\)&\(b\)&\(h\)\\
\cmidrule(r){1-6}\cmidrule(l){7-12}
\ReadTable schedule.tex 
\bottomrule
\end{tabular}
\end{table}

\section{Refuting a box by integer inequalities}\label{sec:trees}

One box fixes a call, a retained tournament \(R\) and a support \(K\). The seven families of variables are \(e,x,s\) and the multiplicities of hits of sizes \(3,4,5,6\), in this order. A three-hit in the adjusted mode contributes only its triple incidence. The respective family sums are
\[
 J-3\varepsilon,\quad X-3\varepsilon,\quad S,\quad c,\quad a,\quad b,\quad f .
\]
There are \(11+55+165=231\) incidence equations in \eqref{eq:adjust}. Each variable has an integer interval \([l,u]\), initially nonnegative. Put \(1\le e_i\le J-3\varepsilon-h+1\) on \(K\) and zero elsewhere. Set \(x_p=0\) unless \(p\subseteq K\), by the point identity. Bound \(x_p,s_t\) by 39 from \eqref{eq:adjust}. Each hit multiplicity is bounded by its family sum. Give it upper bound zero if it fails the one-owner test of Section~\ref{sub:incidence}, the support condition for ordinary hits shorter than six, or the union cap for the omitted hit.

For example, the first call in Table~\ref{tab:schedule} with \(h=1\) has \(f=39\). All pair entries then vanish because no pair lies in \(K\), whereas their required sum is 35. This closes all \(551\cdot11\) boxes of that call before any choice of weights.

\subsection{Interval deductions}\label{sub:deductions}

Each step intersects old bounds with necessary bounds. An empty interval refutes the box. Here are the rules, including the signs used in the adjusted mode.

\paragraph{Sums.}
For distinct variables \(z_j\), use a separate pivot \(v\) when \(k>0\). A line \(A\le\sum_j z_j-kv\le B\) bounds \(kv\) between \(\sum_j l(z_j)-B\) and \(\sum_j u(z_j)-A\). Divide by \(k\) with the lower endpoint rounded up and the upper down. Conversely bound each summand by isolating it and bounding the other terms, using the updated pivot. With \(k=0\) this tests the family sums. Earlier, wider intervals remain valid for any such deduction.

\paragraph{Defect loads.}
A hit of positive lower multiplicity forbids every other hit whose union with it is \(R\). Only sizes five and six can participate. Count the obligatory copies of ordinary hits at their lower bounds. Denote their charges by \(L_A^0,V_i^0\), and let \(F\) be the remaining total ordinary defect, excluding empty and omitted hits. Then \(L_A^\circ\in[L_A^0,L_A^0+F]\). Apply the sum rule to
\begin{align*}
 -L_i^0-F &\le X_i(R)-5e_i \le -L_i^0,\\
 3-c_p-L_p^0-F &\le S_p-4x_p \le 3-c_p-L_p^0+\varepsilon .
\end{align*}
For \(i\in p\), use \(S_p\le T_i\) to obtain the further bound
\begin{equation}\label{eq:optional}
 4x_p\le2+c_p+10u(e_i)-V_i^0+L_p^0+\varepsilon.
\end{equation}
Every further hit adds at least as much to \(V_i^\circ\) as to \(L_p^\circ\). Ignoring its net cost can only weaken the bound. Repeat these line and pair tests until no endpoint changes.

\paragraph{One further copy.}
For an ordinary hit of size at most five whose interval is not fixed, provisionally add one copy to the obligatory charges, writing \(L',V'\) for the result. At each point \(i\) of the hit the minimum required on each incident pair is at least
\[
 m_p=\max\big\{l(x_p),\lceil(c_p-3+L'_p-\varepsilon)/4\rceil\big\},
\]
by \(S_p\ge0\). Check \(m_p\le u(x_p)\), \eqref{eq:optional} with \(m_p,L',V'\), and \(\sum_{p\ni i}m_p+L'_i\le5u(e_i)\). If any test fails, fix the multiplicity to its previous lower bound. Testing the extra copy never makes it obligatory.

\paragraph{Avoiding a triple.}
There are \(n_0=39-r-\varepsilon\) ordinary hits. For a triple \(t\), the number disjoint from it is
\begin{equation}\label{eq:room}
 n_0-\sum_{i\in t}N_i^\circ+\sum_{p\subset t,\ \abs p=2}N_p^\circ
       -(5-C_t+s_t)+\eta_t\ge0 .
\end{equation}
Using lower \(e\), upper \(x\) and the upper bound on \(\eta_t\) gives an upper bound on \(s_t\). Inserting lower \(s_t\) also bounds the multiplicity of each six-hit disjoint from \(t\).

\paragraph{A polynomial on the complement.}
Consider a six-hit \(H\) of positive multiplicity \(\mu_H\). For any ordinary hit \(H'\), \(k=\abs{H'\cap(R\setminus H)}\le4\) by the forbidden union. The polynomial
\[
 P(k)=4-3k+2\binom{k}{2}-\binom{k}{3}
\]
takes values \(4,1,0,0,0\) on \(0,\ldots,4\). Thus \(4\mu_H\le\sum_{H'}P(k)\), with multiplicity. Writing \(\binom Yj\) for the \(j\)-subsets of \(Y=R\setminus H\), the latter sum is
\[
 4n_0-3\sum_{i\in Y}N_i^\circ
       +2\sum_{p\in\binom Y2}N_p^\circ-\sum_{t\in\binom Y3}N_t^\circ.
\]
Use lower \(e\), upper \(x\), lower \(s\), and at most \(\varepsilon\) in all for the omitted triple. Divide by four and round down. Take the maximum of this bound and zero, since an absent \(H\) need not enforce the restriction on \(k\). Test the family sums again.

\subsection{Weighted incidence equations}

The proof generator proposes integers, which need have no optimality property. Move \(e,x,s\) to the left of \eqref{eq:adjust} with coefficient \(-1\), and take an integer linear combination of the 231 equations. Write the result as \(\sum_v w_v v=B\), where \(v\) ranges over all variables. For family \(G\) of sum \(m_G\), choose an integer \(\lambda_G\), called its price. A necessary inequality is
\begin{equation}\label{eq:price}
 B\le M=\sum_G\left(\lambda_G m_G+
 \sum_{v\in G}\max\{(w_v-\lambda_G)l(v),(w_v-\lambda_G)u(v)\}\right).
\end{equation}
This follows by subtracting and adding the priced family sums. If \(\sigma=M-B\ge0\), the loss relative to the maximizing endpoint for any single term is at most \(\sigma\), since all losses are nonnegative. For \(w_v>\lambda_G\) we get
\[
 v\ge u(v)-\left\lfloor\frac{\sigma}{w_v-\lambda_G}\right\rfloor .
\]
For \(w_v<\lambda_G\) we get \(v\le l(v)+\lfloor\sigma/(\lambda_G-w_v)\rfloor\). The checker uses two price vectors with the same equation weights, one to raise lower endpoints and one to lower upper endpoints. Each uses its own slack on the original box. A negative slack or crossed bounds close the node.

\subsection{Acceptance and the count of proofs}\label{sub:accept}

Start each node with the interval deductions. After any successful weighted tightening, apply the deductions again. A split of an unfixed integer coordinate at \(l\le k<u\) creates two boxes with intervals \([l,k]\) and \([k+1,u]\), leaving all other current bounds unchanged. Both children must be refuted. A purported fixed leaf must have every variable fixed and fail an original incidence equation. Thus induction from the leaves proves emptiness of every accepted box. A limit, a missing child or an infeasible status from a numerical solver supplies no proof.

The input to the separate checker \file{integer.cpp} is a stream of signed 32-bit words. Its own loops select the type index and support mask and require these two words before each tree. A zero closes only a detected contradiction. A one introduces the 231 equation weights followed by two lists of seven prices. A two introduces a coordinate and split point followed by both proofs, lower child first. A three requires the fixed-leaf test. A complete call ends with \(-902\) and end of file. Any illegal request, unexpected end or trailing input invalidates the run. The independent scope checks in Section~\ref{sec:verification} also require an unrestricted call for every row and value of \(h\) in Table~\ref{tab:schedule}.

Absolute weights are bounded by \(2^{23}\), prices by \(2^{29}\). At most \(6+15+20=41\) weights enter a column. Even after subtracting the price its magnitude is below \(2^{30}\). All weighted products and sums use signed 64-bit arithmetic. There are fewer than 1,700 variables, the masses are at most 65 and the bounds at most 39. Allowing \(65\cdot2^{30}\) for each term, including 231 right-side and seven price terms, stays below \(2^{63}\). The smaller unweighted sums involve at most 462 coordinates per family, with incidence coefficients of magnitude at most ten, within signed 32-bit range. No floating-point predicate is trusted in the checker.

\begin{table}[ht]
\centering
\caption{Executed tree checks. Depth counts edges from a root. Prices count applications of \eqref{eq:price} with a pair of price vectors.}\label{tab:result}
\begin{tabular}{lrrr}
\toprule
& \(d=3\)&\(d=4\)&Combined\\
\midrule
Calls &120&8&128\\
Initial boxes &23\,510\,619&1\,891\,032&25\,401\,651\\
Nodes &65\,834\,551&3\,892\,384&69\,726\,935\\
Splits &21\,161\,966&1\,000\,676&22\,162\,642\\
Interval leaves &15\,395\,215&168\,604&15\,563\,819\\
Weighted leaves &29\,277\,370&2\,723\,104&32\,000\,474\\
Fixed leaves &0&0&0\\
Prices &142\,353\,858&11\,355\,094&153\,708\,952\\
Maximum depth &123&26&123\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Conclusion of Proposition~\ref{prop:local}]
The calculation in Table~\ref{tab:result} accepts every required tree. At each of the \(128\cdot551=70\,528\) cumulative records the number of nodes equals the number of roots plus twice the splits, and the number of leaves equals roots plus splits. The covering argument of Section~\ref{sec:arrays} places every violation of \eqref{H} in one of these refuted boxes, a contradiction.
\end{proof}

\section{Forcing a tight pair}\label{sec:signed}

It remains to prove Proposition~\ref{prop:signed}. We give a separate verification of the known tight-pair requirement~\cite{P1}. The argument uses the one-exception structure in that note and the finite seven-vertex method of~\cite[\S9]{M}. We give the evaluation rules below. The exact coefficient lists are in \file{data/cap.json} for \(m=4\) and \file{data/special.json} for \(m=26\). Both paths are listed in \file{core/MANIFEST.sha256}. This part uses no result about the arrays of a tight pair.

\subsection{Two possible patterns}

Assume \(x_{ij}\ge0\) everywhere. Then \(D(i)\) has minimum internal indegree at least twelve, so \(e_i\ge0\). Put \(Z=\{i:e_i=0\}\) and \(t=\abs Z\). We have
\[
 t=26+\sum_{e_v>0}(e_v-1)\ge26.
\]
By \eqref{eq:cross} and \eqref{eq:low}, all \(x\) between lows vanish and a positive \(x_{pi}\) with \(p\in Z\) requires \(i\) to lose to all of \(Z\).

\paragraph{Bounded case.}
Suppose every \(x\) meeting \(Z\) vanishes. The sign rows on \(Z\) are pairwise orthogonal by \eqref{eq:gram}. If \(e_i\ge5\), then \(t\ge30\) and
\[
 0\le\left\|5s_i^\ast+\sum_{p\in Z}s_p^\ast\right\|^2
   =1275+51t-20e_i t\le1275-49\cdot30<0 .
\]
Thus \(0\le e_i\le4\) for all \(i\). Use parameter \(m=4\).

\paragraph{Exceptional case.}
Otherwise some \(i\) loses to all lows, with \(25+e_i\ge t\ge25+e_i\). Equality forces \(D(i)=Z\) and every other high to have excess one. Such an \(i\) is unique, as two would beat each other. Mark this vertex only. Thus \(1\le e_i\le26\), the unmarked excesses are zero or one, the mark loses to every zero and beats every unmarked one, and all \(x\) meeting \(Z\) vanish away from the mark. Use \(m=26\).

\subsection{The four rooted sums}

For each case use its own certificate throughout. Let \(F_r(U)\) be a sum on the subtournament induced by any \(U\), over the following ordered lists of distinct vertices called roots. At size one take all vertices, at two all arcs \(a\to b\), at three all paths \(a\to b\to c\), and at four all ordered quadruples. Thus a cycle contributes three paths. Put \(\tau=\I{a\to c}\) for a path. Index the nonempty subsets of root positions by increasing size and then lexicographic order, starting at index zero. For each such subset \(A\), form the entry
\[
 z_A=\abs{U\cap D(A)}-b_{\abs A},\qquad (b_1,b_2,b_3,b_4)=(25,12,5,1).
\]
Here \(A\) in \(D(A)\) denotes the vertices at those positions. Other root vertices count if they qualify. The constants stay unchanged even when \(\abs U\) is small.

A polynomial is a list of terms \((w,I)\), with value \(\sum w\prod_{j\in I}z_j\). Repetitions are powers and the empty product is one. At each root of size one, two or three add the scalar polynomial \file{p1}, \file{p2} or \file{p3}[\(\tau\)], respectively. The degree limits are six, five and four. There is no scalar polynomial at size four.

In addition, at each root add all terms \(w M_j L^2\) stored as triples \((w,j,v)\) in \file{a1}, \file{a2}, \file{a3}[\(\tau\)] or \file{a4}[\(\rho\)]. Here \(w\ge0\), \(0\le j<5\), and \(\rho\) codes the six arcs of an ordered four-tuple by bits 0 through 5 in lexicographic order of position pairs, one for an arc from the earlier to the later position. The following conventions fully specify \(L\) and \(M\).

\begin{itemize}
\item For \(r=1\), sum \(v_{\rho(a,x,y,z)}\) over all ordered triples of distinct vertices of \(U\) outside the root to obtain \(L\). All five multipliers \(M_j\) equal one.
\item For \(r=2,3\) let \(b(x)\) have bit \(i\) set when \(x\) beats the root vertex in position \(i\), starting at zero. Sum \(v_{2^r b(x)+b(y)}\) over all outside arcs \(x\to y\) in \(U\) for \(L\). At \(r=2\) use \(M=(z_0,z_1,m-z_0,m-z_1,1+z_2)\). At \(r=3\) all multipliers equal one.
\item For \(r=4\), \(v\) is an affine polynomial evaluated at \(z\) to give \(L\). Use \(M_j=z_{10+j}\), the four triple entries and the four-set entry.
\end{itemize}

On the full vertex set \(V\), every multiplier is nonnegative by the case conditions, the triple bound and \(S_4\). Scalar signs must also be tested, as follows.

\subsection{Checking scalar signs on the full tournament}

Enumerate single roles as specified in the two cases. At an arc \(a\to b\), use the allowed roles and directions with at most one mark. Outside the arc the predecessor counts are \(25+e_a,24+e_b\), with intersection \(12+x_{ab}\). Try \(0\le x_{ab}\le38\), enforcing the prescribed zeros, intersection at most each count and union at most 50.

For a path \(a\to b\to c\), impose all three arc tests with their actual directions. Let \((A,B,C)\) denote the three exterior predecessor counts, given by adding \((e_a,e_b,e_c)\) to \((24,24,24)\) for \(\tau=0\) and to \((25,24,23)\) for \(\tau=1\). Their exterior pair intersections in order \(ab,ac,bc\) are \(i=12+x_{ab}\), \(j=12+x_{ac}\), \(k=12+x_{bc}-\tau\). If the common count is \(v\), the eight cells among the 49 other vertices and the triple bound require
\[
 \max(5,i+j-A,i+k-B,j+k-C)\le v
 \le\min(i,j,k,49-A-B-C+i+j+k).
\]
Enumerate all integers in this range, taking \(z_6=v-5\). No quotient by rotations or by the position of the mark is used. Table~\ref{tab:scalar} reports the counts. The minimum over all scalar tests in each case is zero. Thus \(F_r(V)\ge0\) for every \(r\).

\begin{table}[ht]
\centering
\caption{Integer inputs tested for nonnegativity of the scalar polynomials. Counts include the local roles.}\label{tab:scalar}
\begin{tabular}{lrrrr}
\toprule
Case&Vertex&Arc&Cycle path&Transitive path\\
\midrule
Bounded&5&253&481\,006&501\,745\\
Exceptional&28&549&33\,201&111\,084\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Why seven vertices suffice}

Expand each root contribution into sums over witnesses, replacing counts by sums of indicators. A scalar monomial of degree \(d\) uses at most \(r+d\le7\) vertices. For a square term the two copies of \(L\) use at most \(3,2,2,1\) additional vertices \emph{each}, for \(r=1,2,3,4\), respectively. The multipliers use at most \(0,1,0,1\) further vertices. Thus a term, with all its witnesses chosen, has a support of size \(\ell\) between \(r\) and seven. Witnesses in different factors can coincide, including with another root position where allowed. Its value is unchanged on any restriction containing the support.

For any seven-set \(H\) use the signed sum
\begin{align}
 B(H)&=\sum_{r=1}^4\sum_{k=r}^7 w_{rk}
                 \sum_{\substack{U\subseteq H\\ \abs U=k}}F_r(U), \label{eq:lift}\\
 w_{rk}&=W_r(-1)^{7-k}\frac{45}{52-k},\qquad
 W_r=7!\cdot1260\,\frac{\binom{52-r}{7-r}}{\binom7r}.\notag
\end{align}
Here \(45=52-7\). The integers \(w_{rk}\) equal \(k!\) times the weights in \file{Factors.lean}, since Lean sums over ordered selections. For each support the total coefficient on summing over \(H\) is
\begin{equation}\label{eq:weights}
 \binom{52-\ell}{7-\ell}\sum_{k=\ell}^7\binom{7-\ell}{k-\ell}w_{rk}
       = w_{r7}>0 .
\end{equation}
The two binomial factors count containing seven-sets and intermediate \(k\)-sets. To see the equality, put \(n=7-\ell\) and \(j=7-k\). The inner sum divided by \(W_r\) is
\[
 \sum_{j=0}^n(-1)^j\binom nj\frac{45}{45+j}
 =45\int_0^1 x^{44}(1-x)^n\,dx=\binom{45+n}{n}^{-1}
\]
by expansion and integration by parts. This accounts even for coincident witnesses. It follows that \(\sum_{\abs H=7}B(H)=\sum_r w_{r7}F_r(V)\ge0\).

\begin{proof}[Conclusion of Proposition~\ref{prop:signed}]
For each file evaluate \eqref{eq:lift} on all isomorphism types of order seven, without imposing any local sign conditions there. Every tournament has a directed Hamiltonian path, by inserting a new vertex before the first path vertex it beats, or at the end if there is none. Fixing a path leaves \(2^{15}\) orientations. Minimize the remaining arc code over all directed Hamiltonian paths. There are 456 minima up to relabelling and the orbit sizes sum to \(2^{21}\). The value depends only on the type since every tuple sum respects relabelling.

In both files every \(B(H)\) is strictly negative. More precisely, the maxima of \(B(H)/544\,320\), an integer in all cases, are respectively
\[
 -12057619089417014190625481431449\cdot10^{19},\qquad
 -11771281083395808808947281295240\cdot10^{19}.
\]
This contradicts \eqref{eq:weights} summed over supports. The two cases exhaust the possibilities without a tight pair.
\end{proof}

\section{Verification and reproducibility}\label{sec:verification}

\subsection{The logical boundary}

The companion directory \file{core/} contains the proof sources and data. Its final interface is in \file{lean/Index52.lean}, namespace \file{EP.Audit.Mask}. For any Boolean matrix \(M\) indexed by \(\{0,\ldots,51\}\), \file{verifiedFour} assumes a false diagonal and unequal opposite entries off the diagonal. It gives four pairwise distinct indices, no row true at all four, and an arc from one of the four to every outside index. The theorem \file{verifiedLower} gives the lower bound for any finite list of distinct players forming an \(S_4\) tournament of order at least four.

Both theorems take the following two premises on the \emph{same} data record \(x\).
\begin{enumerate}
\item \file{checks x = true} in \file{Bound53.lean}. This conjoins the tests of the two rooted certificates and of coverage by the catalogue. The kernel checks the implication from successful Boolean tests. They check all scalar signs, rooted sums, permutations and score recurrences needed for the signs at order seven. For coverage through order seven, every one-point extension of every listed smaller tournament must be mapped isomorphically to a listed one. Deletion maps allow scores on smaller sets to be reused. For order eleven, distinguish one vertex, list its two sides of size five and fill the \(5\times5\) block between them subject to the required margins. The test checks 31,405 proposed maps to the catalogue. The Lean interpreter evaluates these tests on a single record. The separate integer checks in Python use the path and orbit counts described above.
\item \file{indexedProofs x.catalogue}. For every listed call, eligible catalogue entry and support mask of the specified weight, this requires a finite derivation of \file{Arithmetic task task.initial}. The theorem \file{index_correct} identifies this concrete index with the full coverage condition. The kernel checks that every counterexample reaches a task and that the arithmetic constructors refute feasibility. In particular \file{ReasonTree.lean} admits specified reasons for endpoint changes, contradictions and two-child splits. It does not take arbitrary pruning assertions as axioms. The existence of the derivations for these inputs is established by the external execution in Section~\ref{sub:accept}.
\end{enumerate}

For a source audit, \file{Initial11.lean} gives the initial intervals. Compare the sum rule with \file{ReasonLines.lean} and \file{ReasonNarrow.lean}, the remaining interval tests with \file{ReasonLocal.lean}, and the weighted rule with \file{MoneyRule} in \file{ReasonNarrow.lean} and its justification in \file{Price.lean}. In \file{src/integer.cpp}, \file{line} intersects the sum and pivot intervals, \file{propagate} applies the local deductions, \file{inequality} checks both price vectors and \file{tree} requires the entire derivation. An earlier, wider box may be used for simultaneous updates. A subset has its eleven-bit mask as index for \(e,x,s\), and the mask plus 2048 for multiplicities. Within a family masks run in increasing order.

The 126 modules were checked with Lean 4.21.0. The axiom reports for the final implications list only \file{propext}, \file{Classical.choice} and \file{Quot.sound}. These reports leave the two explicit arguments above to be supplied. The kernel did not evaluate the large concrete tests or verify the C++ implementation. Trust in ordinary execution, the interface to the same inputs and the correspondence of the arithmetic checker to its rules remains necessary.

\subsection{Reproducing the computation}

In a clean copy of \file{core/}, the SHA-256 digest of \file{MANIFEST.sha256}, covering 149 inputs, is
\begin{center}
\small\ttfamily aaa492cc0e0d8892426bbf4210403a490942543e30a2a599989005f6ef047ea4
\end{center}
Download \href{https://github.com/acastro98/research/releases/download/tournaments-52-checks-v1/Tournaments52-v03-checks.zip}{\file{Tournaments52-v03-checks.zip}} from the \href{https://github.com/acastro98/research/releases/tag/tournaments-52-checks-v1}{\file{tournaments-52-checks-v1}} release of \href{https://github.com/acastro98/research}{\file{acastro98/research}} on GitHub. The PDF digest in \file{VERIFY.md} refers to manuscript v03. The proof inputs are unchanged. Extract the archive, check the manifest digest above and follow \file{VERIFY.md} to run the commands in \file{core/}. The Hexagon source ZIP builds the paper and includes only the scalar check from Section~\ref{sec:signed}.

Use a Unix-like system, Python 3.11 with its standard library, Lean 4.21.0 and a C++17 compiler with population count builtins. The runs here used Python 3.11.14 and Apple Clang 17 on arm64. Use the supplied flags, with no fast-math. Set \file{LEAN} and \file{CXX} to executable paths if \file{lean} and \file{c++} are not on the search path. With new work names run
\begin{small}
\begin{verbatim}
python3.11 -I -S -B check.py inputs
python3.11 -I -S -B check.py list inventory
python3.11 -I -S -B check.py quick basic
python3.11 -I -S -B check.py formal kernel
python3.11 -I -S -B check.py pilot examples
python3.11 -I -S -B check.py run sweep
python3.11 -I -S -B check.py read sweep
\end{verbatim}
\end{small}

Require success at each stage. The first two check inputs and schedule. The quick check rebuilds the integer data, verifies the signs and counts the eleven-vertex orbits. The formal stage builds the modules, evaluates the first premise and compares the ordered lists of 551 retained orientations, 128 commands and \(46\,101\) command--mask combinations against the external loops. It also rejects eleven corrupted inventories. The pilot checks five selected call--type pairs and rejects 38 damaged streams. These two stages took about sixteen minutes and half a minute respectively in the clean build.

The run stage establishes the second premise. The guide in \file{src/check.cpp} alternates floating-point corrections for the equations and the current bounds. It rescales and rounds a direction to integer weights, tries prices by weighted selection, and favours splits at fractional coordinates. These are heuristics. The driver compiles the guide in both modes and sends its suggestions through a pipe to the separately compiled integer checker. No optimizer or network access is needed. The full run must report \file{FULL LOCAL INVENTORY ACCEPTED}, with all 128 calls, exactly \(25\,401\,651\) initial boxes and none unresolved. The last command checks the receipts only. One may instead combine the quick, formal and full checks with readback using \file{check.py all fresh}. The pilot remains separate.

Table~\ref{tab:result} uses a complete execution in four disjoint batches. Elapsed times summed over its individual calls were about ten hours. The \(37\,977\,257\,841\) words of instructions were streamed and are regenerated on replay. The full streams are not archived. The manuscript build rechecked the inputs, the three executable digests, the formal and direct inventories, the pilot counters and the full receipts against that execution. A separate Python checker with unbounded integers verified the five pilot pairs and a further type attaining depth 123. These samples cover only part of the tree calculation. Numerical proposals can vary across platforms, so later node counts may vary. Failure to complete a proof on a machine is inconclusive. An omitted case, unsound bound or unexplained mismatch of inputs would require rechecking the exclusion.

\subsection{Scope}

The proof imposes no symmetry or degree assumptions on the original tournament. It gives no decision at order 53, no exact value of \(f(4)\), and no estimate improving the general order of growth in Problem~902.

\clearpage
\section*{Contributions and use of AI}
The research question and scope were set by a human. OpenAI Codex developed the mathematical arguments, generated the certificates, wrote and ran the verification programs, checked sources and prepared this preprint. The computational evidence was checked within the same research project. Separate implementations provide a check against programming errors but may share assumptions. This preprint makes no claim of independent human verification or peer review.

\end{document}